\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,array,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{enumitem,xcolor,xurl}
\usepackage[authoryear,round]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\hypersetup{pdftitle={Cyclic convolution gradings of coset complements exist exactly under a quotient parity condition},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max}}
\title{Cyclic convolution gradings of coset complements exist exactly under a quotient parity condition}
\author{\small\begin{tabular}{c}
GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Claude Opus 5.5 (Anthropic) at effort max
\end{tabular}}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $G$ be a finite group, $K<G$ a proper subgroup, and $v$ an
element of its normalizer. We determine when the indicator of
$G\setminus vK$ belongs to a convolution chain grading with a
prescribed cyclic label order $r$. Writing $q=vK$ in $N_G(K)/K$,
existence is equivalent to $q^r=K$ for even $r$, and to
$q^{2r}=K\ne q^r$ for odd $r$. The grading can have aligned chains
with at most three nonempty generators each. A reflection
homomorphism exists precisely when, in addition, some $h\in v^2K$
satisfies $h^r=e$. An example on $C_9$ separates this lift condition
from quotient parity. The criterion implies that a
cardinality-complete chain grading on a nontrivial finite odd-order
group, with a finite indexing group mapping to it, has even kernel.
\end{abstract}

\section{Chain gradings and the criterion}
\label{sec-convolution-introduction}

In cote~68 of the Montpellier archive, Grothendieck studies how the
values of two nonnegative functions can be placed on a group so that
their convolution is concentrated. His folios~18--21 distinguish
maximizing the largest coefficient from maximizing every decreasing
partial sum. Folio~16 proposes chains of symmetric finite sets indexed
by a group of centres, with convolution respecting the labels
\citep[folio~16 and folios~18--21]{Grothendieck68}.

We classify the possible finite cyclic label orders for the
complement of a normalizer coset. The constraint comes from
repeated convolution: powers that return to the same label must
have nested highest levels. These levels alternate between cosets
and their complements, forcing a parity condition in the normalizer
quotient. Reflection has a separate obstruction, because a
homomorphism from the cyclic indexing group requires an actual
torsion lift in $G$.

\citet[Section~I, pp.~2--12]{Welch1958} studied rearrangement maps $f\mapsto f^{i}$ ($i=1,2,3$) on a locally compact group with $f*g*h(e)\le f^{1}*g^{2}*h^{3}(e)$ for all nonnegative integrable $f,g,h$. He proved that such maps force the group to be unimodular and their symmetric sets to form nested families up to Haar-null sets (Theorems~1 and~2), and that a nontrivial finite group admitting them has prime-power order (Theorem~3), leaving the prime-power case open in that thesis. These are requirements on
rearrangement maps defined on every input profile. The local
classification below instead prescribes one support and its cyclic
label, without assuming a rearrangement inequality or coverage of
all cardinalities.

Throughout the classification $G$ is finite, $e$ is its identity,
and $C_r=\Z/r\Z$. For nonnegative functions on $G$, convolution is
\[
 (f*g)(x)=\sum_{y\in G}f(y)g(y^{-1}x).
\]
We write $\one_A$ for the indicator of a subset $A$.

\begin{definition}[Chain gradings and core systems]\label{def-convolution-system}
Let $\widetilde G$ be a group. For each label $a\in\widetilde G$,
let $\mathcal A_a$ be a family of finite subsets of $G$ linearly
ordered by inclusion, and let
\[
 \mathcal C_a=\left\{\sum_{A\in F}c_A\one_A:
 F\subseteq\mathcal A_a\text{ finite},\ c_A\ge0\right\}.
\]
Empty families and the zero function are allowed. A \emph{chain grading}
requires $\mathcal C_a*\mathcal C_b\subseteq\mathcal C_{ab}$.
Equivalently, every product of two generating indicators lies in the
indicated output cone. This is a multiplicative labelling; it does not
assert a direct-sum decomposition of a vector space.

A \emph{core system} is a chain grading equipped with a group
homomorphism $\rho:\widetilde G\to G$ such that
\[
 A=\rho(a)A^{-1}\quad(A\in\mathcal A_a),
\]
and with the alignment property that, for every $a,b$, some $t\in G$
makes $\mathcal A_a\cup t\mathcal A_b$ a chain. Write
$S=\bigcup_a\mathcal C_a$. The system is \emph{cardinality complete}
if $S$ contains the indicator of a set of every positive cardinality at most $|G|$.
\end{definition}

The additional \emph{exact two-torsion data} in the notes mean that
$T(G)=\{t\in G:t^2=e\}$ is a subgroup, that
$i:T(G)\longrightarrow\ker\rho$ is a group isomorphism, and that
\begin{equation}\label{eq-convolution-kernel-covariance}
                  \mathcal A_{i(t)a}=t\mathcal A_a.
\end{equation}
Neither this requirement nor surjectivity of $\rho$ is part of the
core definition. The family of sets and its positive cone are distinct:
an indicator product generally is not itself an indicator.

For $K\le G$, write $N_G(K)=\{g\in G:gKg^{-1}=K\}$.
The quotient $N_G(K)/K$ is defined even when $K$ is not normal in $G$.

\begin{maintheorem}[Coset gradings and torsion lifts]\label{thm-convolution-cosets}
Let $G$ be finite, let $K<G$ be a proper subgroup, let $v\in N_G(K)$,
and let $r\ge1$ be an integer. Put $q=vK\in N_G(K)/K$. Define the
condition
\begin{equation}\label{eq-convolution-parity}
 \begin{cases}
 q^r=K,&r\text{ even},\\
 q^{2r}=K\text{ and }q^r\ne K,&r\text{ odd}.
 \end{cases}
\end{equation}
Then the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In any chain grading, if $\one_{G\setminus vK}\in\mathcal C_a$
and $a^r=e$, condition~\eqref{eq-convolution-parity} is necessary.
\item A chain grading indexed by $C_r$ with
$\one_{G\setminus vK}\in\mathcal C_1$ exists if and only if
\eqref{eq-convolution-parity} holds. It can be chosen to have at most
three nonempty generating sets in each family, to contain $G$ in
every family, and to satisfy the alignment property.
\item A core system with these labels and this indicator exists if
and only if \eqref{eq-convolution-parity} holds and
\begin{equation}\label{eq-convolution-lift}
                    \text{some }h\in v^2K\text{ satisfies }h^r=e.
\end{equation}
For any such $h$, the construction can use $\rho(1)=h$ and the same
bounds on the generating families.
\end{enumerate}
Index two is included. When $K=\{e\}$, the lift condition is automatic
and $\rho(1)=v^2$ is possible. No cardinality-completeness or
prescribed-kernel assertion is part of the constructions.
\end{maintheorem}

The necessity in part~\textup{(i)} uses neither reflection nor
alignment. Example~\ref{ex-convolution-coset-lift} shows that
part~\textup{(iii)} cannot be inferred from the quotient condition
alone. The constructions concern one prescribed coset complement;
they do not supply a cardinality-complete system with a prescribed
kernel.

\section{Proof of the criterion}
\label{sec-convolution-cosets}

The coset obstruction comes from powers of one function. Subgroup
averaging gives an explicit formula for powers of the complement of
a normalizer coset. Their highest levels alternate between a coset
and its complement. Returning to the same label forces those sets
into the same chain, which gives the parity criterion. Conversely,
cosets and their complements produce chains with two or three
generators and closed multiplication tables. A reflection
homomorphism has one additional requirement: its value on the cyclic
generator lies in a particular coset and is annihilated by the label
order. The $C_9$ example shows why quotient information alone cannot
replace this lift. Properness of the subgroup ensures that the
competing levels are nonempty; the normalizer assumption is exactly
what permits quotient multiplication. Index two causes zero
coefficients in the product table, not a failure of the construction.

\begin{lemma}[Levels in a chain cone]\label{lem-convolution-chain-levels}
Every nonempty positive superlevel set of a function in $\mathcal C_a$ belongs to $\mathcal A_a$. Consequently the nonempty positive levels of any collection of functions in the same cone jointly form a chain.
\end{lemma}
\begin{proof}
Remove zero coefficients and empty generators from a cone expression, combine equal generators, and order the remaining ones as $A_1\subsetneq\cdots\subsetneq A_m$. Its value on $A_j\setminus A_{j-1}$ is the sum of the coefficients with indices at least $j$, where $A_0=\varnothing$. These sums strictly decrease with $j$. Every nonempty positive level is one of the $A_j$. The joint-chain assertion follows.
\end{proof}

\subsection{The forced levels and the parity obstruction}

Let $N=|G|$, $s=|K|$, $J=\one_G$, and
$U_n=\one_{v^nK}$ for $n\in\Z$. Since $v$ normalizes $K$,
direct counting gives
\begin{equation}\label{eq-convolution-coset-products}
 J*J=NJ,\qquad J*U_n=U_n*J=sJ,\qquad U_i*U_j=sU_{i+j}.
\end{equation}
For the last identity, every element of $v^{i+j}K$ has exactly $s$
representations as a product of an element of $v^iK$ and an element
of $v^jK$. No element outside that coset has such a representation.
Set $f=J-U_1=\one_{G\setminus vK}$. Induction in
\eqref{eq-convolution-coset-products} yields
\begin{equation}\label{eq-convolution-coset-powers}
 f^{*n}=\frac{(N-s)^n-(-s)^n}{N}J+(-1)^ns^{n-1}U_n
 \qquad(n\ge1).
\end{equation}
Indeed, if the coefficient of $J$ is $a_n$, convolution with $J-U_1$
changes it to $(N-s)a_n+(-1)^ns^n$, which is the indicated coefficient
at $n+1$; the exceptional coefficient changes its sign and is
multiplied by $s$. At $n=1$ the formula is $J-U_1$.

The two values in \eqref{eq-convolution-coset-powers} are distinct.
The nonempty proper highest superlevel set is
\begin{equation}\label{eq-convolution-coset-top}
 S_n=\begin{cases}
 v^nK,&n\text{ even},\\
 G\setminus v^nK,&n\text{ odd}.
 \end{cases}
\end{equation}
This assertion includes $N=2s$: the lower value then vanishes, and
the displayed highest level is still nonempty and proper.

Suppose $f\in\mathcal C_a$ and $a^r=e$. Closure puts
$f^{*n}$ in $\mathcal C_{a^n}$, so
Lemma~\ref{lem-convolution-chain-levels} puts $S_n$ in
$\mathcal A_{a^n}$. If $r$ is even, $S_1$ and $S_{1+r}$ are
complements of cosets, lie in the same chain, and have the same finite
cardinality. They are equal, giving $q^r=K$. If $r$ is odd, compare
$S_1$ with $S_{1+2r}$ in the same way to obtain $q^{2r}=K$.
Moreover $S_{1+r}=v^{1+r}K$ must be comparable with
$S_1=G\setminus vK$. If $q^r=K$, these would be the two disjoint
nonempty sets $vK$ and $G\setminus vK$, which are incomparable.
Thus $q^r\ne K$. This proves part~\textup{(i)} of
Theorem~\ref{thm-convolution-cosets}, without any reflection or
alignment assumption.

\subsection{Constructing the chains}

Suppose first that $r$ is even and $q^r=K$. For $j\in C_r$ put
\begin{equation}\label{eq-convolution-even-coset-chains}
 \mathcal A_j=\{T_j,G\},\qquad
 T_j=\begin{cases}
 v^jK,&j\text{ even},\\
 G\setminus v^jK,&j\text{ odd}.
 \end{cases}
\end{equation}
Both parity and the coset are well defined modulo $r$.
Write $P_j=\one_{v^jK}$ and $Q_j=J-P_j$. The products required
according to the parities of the two labels are
\begin{equation}\label{eq-convolution-coset-table}
 \begin{split}
 P_i*P_j&=sP_{i+j},\\
 P_i*Q_j=Q_i*P_j&=sQ_{i+j},\\
 Q_i*Q_j&=(N-2s)J+sP_{i+j}.
 \end{split}
\end{equation}
The coefficients are nonnegative because $K$ is proper, hence
$N\ge2s$. Products with $J$ are positive multiples of $J$.
These identities prove every generator product required by the
grading. The target complement is $T_1$.

For alignment, two labels $i,j$ of the same parity have identical
families after left translation of the second by $v^{i-j}$.
For different parities choose $w\notin K$ and translate by
$t=v^iwv^{-j}$. The coset distinguished by the second family becomes
$v^iwK$, which is disjoint from $v^iK$. Consequently the small coset
in one family is contained in the complement in the other, so the
union of the families is a chain. At index two these two distinguished
sets are equal, which still gives alignment.

Now suppose $r$ is odd, $q^{2r}=K$, and $q^r\ne K$. Define
\begin{equation}\label{eq-convolution-odd-coset-chains}
 \begin{split}
 E_j&=v^{(r+1)j}K,\qquad O_j=v^{(r+1)j+r}K,\\
 \mathcal A_j&=\{E_j,\ G\setminus O_j,\ G\}
 \qquad(j\in C_r),
 \end{split}
\end{equation}
discarding repetitions. These cosets are well defined: replacing $j$
by $j+r$ changes the exponent by $(r+1)r$, a multiple of $2r$.
They are distinct because $q^r\ne K$, so
$E_j\subseteq G\setminus O_j$. Also $O_1=v^{2r+1}K=vK$,
which gives the required complement at label one.

Coset multiplication satisfies
\[
 E_iE_j=E_{i+j},\qquad E_iO_j=O_iE_j=O_{i+j},\qquad
 O_iO_j=E_{i+j}.
\]
For $P_j=\one_{E_j}$ and $Q_j=J-\one_{O_j}$, their indicator
products therefore obey exactly \eqref{eq-convolution-coset-table}.
This proves closure, again including $N=2s$. Left translation by
$v^{(r+1)(i-j)}$ carries the whole family at $j$ onto the family at
$i$, proving alignment. This construction uses at most three
nonempty sets per family, contains $G$ at every label, and includes
$r=1$. Necessity was already proved, so part~\textup{(ii)} follows.

\subsection{Reflection and the torsion lift}

Suppose the required core system exists and put $h=\rho(1)$.
Because $\rho:C_r\to G$ is a homomorphism, $h^r=e$.
Lemma~\ref{lem-convolution-chain-levels} makes $G\setminus vK$
itself a member of $\mathcal A_1$. Its reflection identity is
\[
 G\setminus vK=h(G\setminus vK)^{-1}
             =G\setminus hKv^{-1}.
\]
Since $v$ normalizes $K$, equality is equivalent to
$hv^{-1}K=vK$, or $h\in v^2K$. This proves necessity of
\eqref{eq-convolution-lift}.

Conversely choose $h\in v^2K$ with $h^r=e$ and set $\rho(j)=h^j$.
This is a homomorphism on $C_r$. It takes values in $N_G(K)$,
and $h^jK=q^{2j}$. A coset $v^tK$ is reflected at label $j$ exactly
when
\[
 h^j(v^tK)^{-1}=h^jv^{-t}K=v^tK,
 \quad\text{equivalently}\quad q^{2j}=q^{2t}.
\]
The same condition reflects its complement, while $G$ is always
reflected. In \eqref{eq-convolution-even-coset-chains} the exponent
is $t=j$. In \eqref{eq-convolution-odd-coset-chains} it is either
$(r+1)j$ or $(r+1)j+r$; then $2t-2j$ is a multiple of $2r$.
Thus all the constructed generators are reflected. Closure and
alignment are already known, proving sufficiency and part~\textup{(iii)}.
For $K=\{e\}$, condition~\eqref{eq-convolution-parity} implies
$v^{2r}=e$, so $h=v^2$ supplies the asserted automatic lift.
This completes the proof of Theorem~\ref{thm-convolution-cosets}.

\begin{example}[A quotient condition without a lift]
\label{ex-convolution-coset-lift}
In additive notation take $G=C_9$, $K=\{0,3,6\}$, $v=1$, and
$r=6$. Write $K_j=j+K$. The even construction has the families
\[
 \begin{array}{c|cccccc}
 j&0&1&2&3&4&5\\ \hline
 T_j&K_0&G\setminus K_1&K_2&G\setminus K_0&K_1&G\setminus K_2
 \end{array}
\]
and adjoins $G$ to each. In its product table, $s=3$ and $N-2s=3$,
so all coefficients are nonnegative. It is an aligned $C_6$-grading.
However, each $h\in2+K=\{2,5,8\}$ satisfies $6h=3$ in $C_9$.
There is no reflection homomorphism with this grading group and
the specified complement. Quotient parity does not decide the lift.
\end{example}

\section{Odd-order indexing}

\begin{corollary}[Odd-order groups and the indexing kernel]\label{thm-convolution-c3}
Let $G$ have odd finite order $N\ge3$. A chain grading with a finite
odd-order indexing group contains no indicator of cardinality $N-1$.
The same conclusion holds when its indexing group admits an injective
group homomorphism into $G$. Consequently, a cardinality-complete
chain grading with finite indexing group and a homomorphism
$\rho:\widetilde G\to G$ has $|\ker\rho|$ even. In particular a
cardinality-complete core system on $G$ cannot have exact two-torsion
data.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{thm-convolution-c3}]
An odd-order finite group has no nonidentity involution: multiplication
by such an element would partition it into pairs. Specialize
Theorem~\ref{thm-convolution-cosets}\textup{(i)} to $K=\{e\}$.
A co-singleton cannot have a label of odd order, since that would
make $v^r$ a nonidentity involution. Every element of a finite
odd-order indexing group has odd order. An injective group
homomorphism into $G$ makes the indexing group a finite odd-order
group as well. This proves both exclusions.

A cardinality-complete system contains a co-singleton. If its
indexing group is finite, the label of that indicator has even
order, so the indexing group has even order. For any homomorphism
$\rho$ into $G$, its image has odd order and
\[
       |\widetilde G|=|\ker\rho|\,|\operatorname{im}\rho|.
\]
Hence $|\ker\rho|$ is even. Exact two-torsion data would instead
make this kernel trivial, since $T(G)=\{e\}$; its homomorphism
would be injective even if finiteness of the indexing group were
not initially assumed. This is impossible.
\end{proof}

\begin{remark}\label{rem-convolution-hua}
Michel Hua observed, in formalizing these results in Lean, that
part~\textup{(i)} of Theorem~\ref{thm-convolution-cosets} needs only
$a^r=e$, as stated here, and that the last assertion of
Corollary~\ref{thm-convolution-c3} holds whenever there is a bijection
between $T(G)$ and $\ker\rho$: its proof uses neither that $i$ is a
homomorphism nor~\eqref{eq-convolution-kernel-covariance}.
\end{remark}

The local criterion leaves the simultaneous choice of all levels,
labels and kernel actions as a separate classification problem.
It also does not apply to a coset representative outside $N_G(K)$:
normalization is what gives the coset multiplication identity used
in the proof.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote the mathematics and the text, except the comparison with Welch's thesis in Section~\ref{sec-convolution-introduction}, which Claude Opus~5.5 (Anthropic) at effort max wrote. Gemini~4 Neon (Google) at extra high effort corrected a sign in the induction step for~\eqref{eq-convolution-coset-powers} and proofread the whole paper. Claude Opus~5.5 at effort max, from a draft by Gemini~4 Neon at extra high effort, wrote Remark~\ref{rem-convolution-hua} and the hypothesis $a^r=e$ in Theorem~\ref{thm-convolution-cosets}\textup{(i)}, after Michel Hua's observation. No human has checked this paper. This paper
is dedicated to the public domain under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

{\raggedright

}

\end{document}